\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=150mm,height=230mm,centering,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Tight Constant-Loss Multi-User Signatures and Multi-Challenge IND-CCA2 Encryption from Polynomial-Modulus Plain LWE Without Random Oracles},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Multi-user security under adaptive secret-key disclosure},
  pdfkeywords={decision LWE, strong signatures, chosen-ciphertext security, tight reductions}}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \ifdefined\pdfglyphtounicode
    \pdfglyphtounicode{parenleftbig}{0028}
    \pdfglyphtounicode{parenrightbig}{0029}
    \pdfglyphtounicode{parenleftbigg}{0028}
    \pdfglyphtounicode{parenrightbigg}{0029}
    \pdfglyphtounicode{parenleftBigg}{0028}
    \pdfglyphtounicode{parenrightBigg}{0029}
    \pdfglyphtounicode{vextendsingle}{007C}
  \fi
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\bits}{\{0,1\}}
\newcommand{\Zq}{\mathbb Z_q}
\newcommand{\transpose}{^{\mathsf T}}
\newcommand{\win}{\mathsf{Win}}
\newcommand{\adv}{\mathsf{Adv}}
\newcommand{\dec}{\mathsf{Dec}}
\newcommand{\tree}{\mathcal T}
\newcommand{\digest}{\mathsf{Dig}}
\newcommand{\event}{\mathcal D}
\newcommand{\midgame}{\mathsf{Mix}}
\newcommand{\concat}{\mathbin{\|}}
\newcommand{\expect}{\mathbb E}
\newcommand{\halfshift}{(q/2)e_{n+1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\title{\Large\bfseries Tight Constant-Loss Multi-User Signatures and\\
  Multi-Challenge IND-CCA2 Encryption from\\
  Polynomial-Modulus Plain LWE Without Random Oracles}
\author{Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}\and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We construct stateless randomized signatures with multi-user strong
unforgeability and public-key encryption with multi-user, multi-challenge
IND-CCA2 security. Both games allow adaptive disclosure of retained secret
keys. The reductions to single-secret decision LWE have coefficients at
most $2045/511$ and $5111/511$, respectively, independent of the numbers of
users, disclosures and oracle calls. For $B$ a power of two linear in the
security parameter, the modulus is $q=B^{32}$ and $q/\sigma=B^{30}$.
Discrete Gaussian and centered binomial errors give separate assumptions.
Each public key carries its own proof parameters. No common setup or random
oracle is needed. The main construction packs a vector of binary challenges
into residues so that one scalar error bound guarantees extraction after
a change of public-key distribution. Only the advantage multiplier is
constant. Sample counts, additive errors and running times depend on the
game budgets, and the polynomial sizes are too large for practical use.
\end{abstract}

\section{Introduction}\label{sec:intro}
A reduction that puts a hidden challenge in one public key must explain that
key if its owner is corrupted. Guessing which user will remain honest can
cost a factor equal to the entire population. Our reductions instead change
one component of \emph{every} key at once. The component being changed is
never part of the secret returned on disclosure. The difficulty is to make
the change useful for extracting a witness from a single accepted proof.

For signatures~\cite{GMR} the adversary must produce a new message--signature pair
at a never-disclosed user, even if the message was signed before. For
multi-user encryption~\cite{BBM} it must distinguish two choices of a single side shared by
all challenges. It may decrypt a modified challenge at the same user or
submit the original to another user. In neither game do we guess a target
user, a signing query or a decryption query.

Han et al.~\cite{HLWG} obtain loss quadratic in the security parameter
for adaptive multi-user security from LWE. We bound the multiplier of
decision advantage by $2045/511$ for signatures and $5111/511$ for
encryption, at polynomial modulus. The cost is in the sizes of the keys
and proofs. Fix either error law throughout; no conversion between the
two assumptions is needed.

\step{Separate roles for the two distributions}
An honest proof key combines a genuine bit commitment key with independent
uniform evaluation matrices. Making the commitment key uniform lets us
switch witnesses statistically, even though the challenge controls which
openings are requested. We restore the genuine key before changing the
evaluation matrices for extraction. Thus we never have to decrypt using
the secret of a commitment key supplied by an LWE test.

\step{Residue-vector packing}
Each proof repetition has two possible checks. With a decryption key we
can predict a bit vector $f$ such that an accepting response to any
challenge $c\ne f$ yields a witness. Without the decryption key, the
verifier evaluates a public branching program for each predicted
bit, weighting the outputs by successive binary place values. Write $G$ for
the gadget matrix of those binary place-value weights~\cite{MP} and
$[\cdot]$ for canonical bit decomposition.
The verifier adds the resulting residue vectors to obtain $Z$ and sets
\[
            c=[Z+\halfshift],\qquad Gc=Z+\halfshift\pmod q.
\]
After a change of key distribution, a hidden vector $\nu$ with last
coordinate one satisfies $\nu\transpose(Z-Gf)=E\bmod q$ with $|E|<q/2$.
Equality $c=f$ would force $E=-q/2\bmod q$. An accepting zero-response
always has prediction zero, so a mismatch gives a one-response. Its
masked assignment, combined with the decrypted mask, supplies a witness.

\subsection{How the reductions use the proof}

The scalar estimate depends on the \emph{length of one path}, not the size
of the computation tree. At a binary test with child vectors $z_0,z_1$,
we add to $z_0$ a public matrix times the digits of the residue difference
$z_1-z_0$. Under projection by $\nu$, the result is one whole child plus
an error bounded by the number of digits times a single sample's error
bound. Even when a test reads the same bit again, the preceding error is
not multiplied by the number of digits. This is what permits a polynomial
modulus across all repetitions.

The following key material belongs to one user. The scalar $B$ that
sets the modulus is unrelated to the indexed matrices $B_i$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Public data & Purpose & Private information\\
\midrule
$A$ & Hashing & Signing retains an opening $X$; $A$ is public.\\
$K$ & Proof commitments & Discard $v$ in real keys; use it for extraction.\\
$B_1,\ldots,B_D$ & Evaluation & The projection secret $s$ exists only after replacement.\\
$K_0,K_1$ & Encryption only & Retain the selector $\beta$ and just $v_\beta$.\\
\bottomrule
\end{tabular}
\end{center}

\step{A second witness that leaves no signing state}
Following the tree-based alternative-witness signature and tight
multi-ciphertext Naor--Yung paradigm~\cite{NY,Sah,HJ} of Hofheinz and Jager,
every signature or ciphertext carries a fresh label with a one-time
verification key. The ordinary witness is a fixed hash opening for signing,
or randomness showing that two ciphertexts encrypt the same bit. The
alternative witness is a private path authorizing the label under a public
root. Only a security experiment keeps paths, so signing remains
stateless. It can therefore issue
signatures without using a signing secret as a witness, or encrypt different
bits in the two slots while proving a true statement. Authenticating the
entire proof as part of the final payload is essential: a new proof on an
old message can be a strong forgery, and a changed proof on an otherwise
identical challenge is a legal decryption query.

\step{Why the encryption proof needs only one middle event}
The recipient keeps one of two decryption secrets, chosen by a fair bit.
After the witness change we can put opposite challenge messages in the two
slots. Reversing the challenge side and the selectors of precisely the
eventually challenged users leaves these ciphertexts unchanged. We prove
this by a bijection on completed transcripts, including all earlier
decryptions. Only a legal query whose two answers disagree can interrupt
the bijection. A single event test covers all such queries, including
queries at users who are later corrupted.

\subsection{Relation to prior work}

\step{Adaptive multi-user security from LWE}
The closest comparison is with Han, Liu, Wang, and Gu~\cite{HLWG}.
Their probabilistic quasi-adaptive hash proof systems give strong
unforgeability and multi-challenge chosen-ciphertext security under
adaptive corruptions. Their loss is independent of the numbers of users,
signatures and ciphertexts. The table compares standard-model results
for these two objectives, not concrete security at equal running time.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Work & Adaptive multi-user game & Base modulus & Loss\\
\midrule
\cite{HLWG} & Strong MUc-CMA & $2^{2\sqrt{\lambda}}$ & $O(\lambda^2)$\\
\cite{HLWG} & MUMCc-CCA & $2^{2\sqrt{\lambda}}$ & $O(\lambda^2)$\\
This work & Stateless sEUF-CMA & $B^{32}$ & $\le 2045/511$\\
This work & Multi-challenge IND-CCA2 & $B^{32}$ & $\le 5111/511$\\
\bottomrule
\end{tabular}
\end{center}
The first two rows use the games of Figures~5 and~6 and the Gaussian
parameter example of Table~4 in the full version of~\cite{HLWG}. Its
public parameters can be shared. The modulus is a choice, not a lower
bound. Their encryption game uses guessing advantage; the conversion
in \secref{sec:games} leaves the asymptotic order unchanged. Our rows
use per-user proof data, either law in \secref{sec:lwe} and
$q/\sigma=B^{30}$. They bound the multiplier of decision advantage for
tests on at most $NL$ rows, apart from the additive terms in
\eqref{eq:sig} and~\eqref{eq:enc}. We do not equate sample counts,
dimensions or simulation costs.

\step{Which LWE instance is used}
In the multi-secret intermediate problem of~\cite{HLWG}, several secrets
multiply the same matrix. Han, Yi, Liu, and Gu~\cite{HYLG} distinguish
this setting from both single-secret LWE and independent instances in
Appendix~G.2 of their full version on inner-product functional encryption.
Here a test receives responses for just one secret. Disjoint row blocks
and independent shifts suffice because users need not share a matrix.
Polynomial moduli
alone are not the distinction: Lai, Liu, and Wang~\cite{LLW} already
obtain almost tight results with polynomial moduli for several primitives,
including signatures.

\step{Proof parameters and disclosure}
Libert, Nguyen, Passel\`egue, and Titiu~\cite{LNPT} already put proof
parameters in each public key and give a choice
$q=\widetilde{O}(n^7)$ (author manuscript, Appendix~F.2--F.4).
Their objective is KDM-CCA2 for affine functions, without adaptive
secret-key disclosure. Theorem~F.2 has a user factor on the soundness
terms. The discussion of multi-instance variants addresses that factor,
not disclosure. This does not give an $O(1)$-loss reduction for the
adaptive multi-user game here; conversely, we do not prove KDM security.

Peikert and Shiehian~\cite{PS} give noninteractive zero knowledge for NP
from plain LWE, including polynomial-modulus parameters. In particular,
their Construction~3.1 and Theorems~3.5--3.7 already introduce gadget-based
vector encoding and evaluation, branching-program evaluation with
polynomial error growth, a half-modulus displacement exclusion step, and a
statistically correlation-intractable replacement distribution under LWE.
Here we specialize and extend that lineage to a direct weighted-residue
computation with a selected-path projection bound and independent-secret
packing, placing each user's evaluation parameters in the individual public
key without a shared reference string and coupling them with private
authentication paths in the adaptive multi-user reductions. Waters, Wee,
and Wu~\cite{WWW} obtain dual-mode multi-theorem NIZK at polynomial
modulus and polynomial modulus-to-noise ratio. Their computational proof
uses a structured reference string and their statistical argument a
uniform random string. Neither mode dispenses with a shared string.
Here we need witness indistinguishability~\cite{FS} during the switch and extraction
under replacement, not a general simulation-sound NIZK~\cite{Sah}. Every proof we
generate has a witness, even when the two slots encrypt different bits.

\step{Uniqueness and tightness}
The limitations of Bader, Jager, Li, and Sch\"age~\cite{BJLS} for simple
reductions from noninteractive assumptions include efficiently
rerandomizable signatures and in particular unique signatures.
For a unique signature, two valid responses to the same message and
verification key must agree. Here, even with both keys fixed, changing a
nonce bit gives different accepting strings. The two witness branches let
the experiment change how it produces a response while keeping the signing
secret fixed. It is the multiplicity of valid signatures, not just the use
of internal coins, that removes the uniqueness premise. Non-uniqueness
alone neither rules out rerandomization nor implies a tight reduction.

\step{Other measures of loss}
Bellare, Riepel, Tessaro, and Zhang~\cite{BRTZ} replace user dependence
by corruption dependence for local games and selected other schemes.
Here neither count multiplies decision advantage. Han, Liu, and
Gu~\cite{HLG} study enhanced KEM security, which permits exposure of
encapsulated keys. Their bounds concern a different game.

Pan and Wagner~\cite{PW} give tight adaptive multi-user signatures from
LWE in the non-programmable random oracle model. The CDH construction of
Yoshioka, Ogata, and Hashimoto~\cite{YOH} avoids a user factor but pays
for oracle queries. Chairattana-Apirom et al.~\cite{CDLTW} give a
Fiat--Shamir signature with a tight strong-unforgeability reduction to
\emph{search} Module-LWE in the random oracle model (Theorem~4.2 of the
full version), without trapdoors in the
scheme. Bacho, Kiltz, and Nishaburi~\cite{BKN} give two-scalar signatures
from DDH without random oracles. For a polynomial signing bound and
suitable parameters their EUF-CMA loss is roughly linear in that bound.
These results provide context, not ingredients of the reductions below.

\section{Assumptions, games and results}\label{sec:model}

\subsection{A single ordinary LWE instance}\label{sec:lwe}
Set $n=\lambda\ge 2$. All logarithms are binary. In the decision form of
learning with errors (LWE)~\cite{Reg}, a test receives a matrix
$A$ with independent uniform rows in $\Zq^n$ and a response vector. The
response is either $As+e$ for one independent uniform $s\in\Zq^n$ and
independent errors, or an independent uniform vector $u$. Its advantage is
\[
 \adv_{\rm LWE}(\mathcal B)=
 \big|\Pr[\mathcal B(A,As+e)=1]-\Pr[\mathcal B(A,u)=1]\big|.
\]
All components, including evaluation matrices, use the same parameters:
\begin{equation}\label{eq:params}
\begin{aligned}
 k&=\max\{4,\lceil\log_2 n\rceil\}, & B&=2^k, & w&=32k,\\
 q&=B^{32}=2^w, & \sigma&=B^2, & t&=2B^4,\\
 D&=nw, & M&=(n+1)w, & L&=4D^2,\\
 \tau&=Lt, & \rho&=(2\tau+1)/q, & \delta&=2^{-2n-1}.
\end{aligned}
\end{equation}
Here $D$ and $M$ are the bit lengths of vectors in $\Zq^n$ and
$\Zq^{n+1}$, respectively. In particular $n\le B\le 8n$ and
$q/\sigma=B^{30}$. Select \emph{one} of the following error laws. In
each case the implementation samples in $[-t,t]$, with distance to the
chosen law at most $\epsilon$ per sample, before reduction modulo $q$.

\step{Discrete Gaussian}
The assumption uses mass proportional to $\exp(-\pi x^2/\sigma^2)$ on
$x\in\mathbb Z$. The parameter $\sigma$ is the Gaussian width. The finite
sampler in \secref{sec:gaussian} gives $\epsilon=2^{1-4B^4}$.

\step{Centered binomial}
Sum $4B^4$ independent fair bits and subtract $2B^4$. This gives variance
$B^4=\sigma^2$, support in $[-t,t]$ and $\epsilon=0$.

The two formulations are separate decision-LWE assumptions. No
equivalence between them or reduction from worst-case problems is used.

\subsection{Adaptive games}\label{sec:games}
Give the adversary all $N$ independently generated public keys first.
Start with empty sets of disclosed and challenged users and empty logs
at each user. The adversary may interleave disclosures with its other
calls. A successful disclosure marks the user and returns its complete
retained key: $X_i$ for signing, $(\beta_i,v_{\beta_i})$ for decryption,
together with public information. Repetition returns the same key.
Key generation discards its coins and all other private values; neither
the proof secret nor the experiment's tree is disclosed. Each randomized
invocation uses fresh private coins.

\begin{definition}[Multi-user sEUF-CMA]\label{def:sig}
The adversary requests at most $Q$ signatures in total, on messages and
at users of its choice. The game records the pairs $(m,\Sigma)$ returned
at each user. The event $\win$ occurs if the final $(i,m,\Sigma)$ verifies
at a never-corrupted user $i$ and $(m,\Sigma)$ is absent from that user's
log. A new signature on a previously signed message counts as a win.
\end{definition}

\begin{definition}[Multi-user, multi-challenge IND-CCA2]\label{def:enc}
Fix a side $d\in\bits$ for the entire game. Each of at most $Q$ challenge
calls specifies a user and an equal-length pair $(m_0,m_1)$, with length
at most $\ell$ bits. Return an independent encryption of $m_d$. No user
may be both corrupted and challenged, in either order. The only excluded
decryption is an exact ciphertext previously returned as a challenge
at that same user. Decryptions before a challenge, ciphertexts with new
proofs, related ciphertexts and cross-user queries are allowed. The
advantage $\adv_{\rm CCA2}$ is the absolute difference of the output-one
probabilities for $d=0$ and $d=1$.
\end{definition}

\step{Calls and termination}
The global budget $Q$ counts successful signatures or challenges, not
rejected attempts. Reject further such requests once the budget is spent.
Only a success appends to a log. Signing is allowed
even after disclosure. Any disclosure before the final triple disqualifies
that user, even if the adversary computed the triple earlier. It may
disclose all users, in which case it cannot win. The triple ends the game.

In the encryption game reject a challenge after disclosure and a
disclosure after challenge at the same user. Each successful challenge
marks its user and logs the exact ciphertext there. Repeated challenges
use fresh coins; lengths may vary between calls. Decryption checks the
exclusion against this user's log at the time of the call. A legal input
can still fail verification. Neither decryption nor a forbidden call
changes the sets, budgets or logs. All rejections return $\bot$, never
a partial plaintext. Messages are binary strings of polynomial length,
including the empty string, which is distinct from $\bot$. The adversary's
output bit ends the game.

\step{Advantage convention}
Write $\Pr_d$ for the law on fixed side $d$. For a fair hidden side $b$
and an output bit $b'$, our full output-one difference satisfies
\[
 \adv_{\rm CCA2}=\big|\Pr_{d=0}[b'=1]-\Pr_{d=1}[b'=1]\big|
                =2\big|\Pr[b'=b]-1/2\big|.
\]
This is twice the guessing advantage in Definition~16 of the full
version of~\cite{HLWG}. The signature quantity is instead the probability
of a win.

\step{Encodings}
Use canonical bit strings throughout. Write tuples in the indicated
order, matrices by rows and vectors by coordinate, with exactly $w$ bits
per residue, least significant first. Reject invalid indices, missing or
extra bits, noncanonical lengths and incorrect padding. We specify the
variable-length fields below. No algorithm takes a user count or an
oracle budget as input.

\subsection{Quantitative bounds}
Fix any polynomial-time adversary, polynomial bounds on users, calls
and lengths, and one error law. For each such choice the reduction gives
a finite family of decision-LWE tests. Let $a$ bound their advantages at
their actual running times. Each receives at most $NL$ rows for one
secret and can ignore unused rows. Define
\begin{equation}\label{eq:account}
 A_* = a+NL\epsilon,\qquad R_*=4D(N+nQ)+2DQ,\qquad
 p_*=\binom Q2 2^{-n}.
\end{equation}
Here $R_*$ bounds the number of bank openings allocated in an experiment,
and $p_*$ bounds the probability of repeated nonces. Let $C_S,C_E$ denote
the numbers of bit commitments per repetition for the two relations in
\secref{sec:relations}.

\begin{theorem}[Multi-user security]\label{thm:main}
For either error law of \secref{sec:lwe} with parameters~\eqref{eq:params},
the stateless signature scheme
of \secref{sec:sign} and the public-key encryption scheme of
\secref{sec:encrypt} are perfectly correct with the indicated bounded
sampler. In Definitions~\ref{def:sig} and~\ref{def:enc}, respectively,
\begin{align}
 \Pr[\win]
 &\le \left(3+\frac{1}{1-\rho}\right) A_*
       +2 C_S M Q N\delta +(N+R_*)2^{D-L}+p_*,\label{eq:sig}\\
 \adv_{\rm CCA2}
 &\le \left(9+\frac{1}{1-\rho}\right) A_*
       +4(C_E M+1)\ell QN\delta +R_*2^{D-L}+p_* .\label{eq:enc}
\end{align}
Each test runs the adversary at most once, without rewinding, with
polynomial simulation overhead. There are four computational comparisons
for signatures and ten for encryption, including one terminal collision
test in each case.
\end{theorem}

The coefficients have the following convenient rational upper bounds,
which also hold for the randomized choice of test in \secref{sec:combine}:
\begin{equation}\label{eq:factors}
     \frac{2045}{511}=4+\frac1{511}<4.002,\qquad
     \frac{5111}{511}=10+\frac1{511}<10.01.
\end{equation}
Constant loss refers only to the multiplier of decision advantage.
The term $NL\epsilon$ accounts for sampling; the other additive terms
pay for statistical changes, guesses and repeated nonces. Simulation
time includes all attempts, disclosures, log operations and decryption
work, including checking proofs throughout the submitted ciphertexts.
Decryption and disclosure counts may have arbitrary polynomial bounds;
$\ell$ limits challenge lengths, not decryption traffic.
The additive terms are negligible for polynomial budgets:
$L=4D^2$, the commitment counts are polynomial, and $\delta$, $2^{-n}$
and the Gaussian implementation error decay at least exponentially.
For $Q>2^n$ the bounds are trivial from $p_*$ alone, so the proofs may
assume $Q\le 2^n$. This restriction is on the proof experiment, not on
the honest algorithms.

\section{Independent rows, hash openings and bit commitments}\label{sec:tools}

We first give the elementary estimates used in both reductions. Distances
between finite distributions are in total variation, denoted by $\Delta$.
Write $|z|_q$ for the least absolute value of an integer representative
of a residue $z$. Since $k\le 2^{k-2}$ for $k\ge4$ by induction, we have
\begin{equation}\label{eq:basic}
 w\le 8B,\quad D\le8B^2,\quad M\le2D\le16B^2,\quad
 L\le2^8B^4,\quad \tau\le2^9B^8.
\end{equation}
Consequently $4\tau<q$ and $\rho<1/1024$: use $2\tau+1\le3\tau$ and
$B\ge16$. Also $D\ge256$, $DM\le L$ and $L\ge M+4n$. These inequalities
apply at the smallest allowed dimension as well as asymptotically.

\subsection{One key change for all users}

\begin{lemma}[Independent blocks]\label{lem:blocks}
Suppose a comparison changes, at every user, a block of at most $L$
independent uniform rows with bounded LWE responses to the same rows
with independent uniform responses, or conversely. Each genuine block
uses a fresh uniform secret. If the rest of the experiment can be run
from these public blocks and locally generated data, the change in any
efficiently tested event is at most $A_*$.
\end{lemma}
\begin{proof}
Partition one decision instance into disjoint blocks $(A_i,b_i)$. Draw
independent uniform shifts $r_i\in\Zq^n$ and supply $(A_i,b_i+A_i r_i)$
as the public blocks. On the LWE side, even conditionally on the original
secret $s$, the new secrets $s+r_i$ are independent uniform vectors
independent of the rows and errors. This joint law does not depend on $s$.
Disjoint blocks give independent rows and errors. On the
uniform side, even conditionally on all matrices and shifts, the responses
are still independent uniform. Couple each ideal error on the LWE side to
its implementation, at cost at most $NL\epsilon$ in total. Running the
rest of the experiment and testing the event gives the claim.
\end{proof}

The reduction knows the shifts but need not know any shifted secret. In
particular, extracting several projections of one response vector would
not suffice: $b\transpose R=s\transpose A\transpose R+e\transpose R$
still involves a single secret. We use independent blocks each time.

\subsection{A hash with a selectable collision test}

Each user has its own independent uniform Ajtai-style hash matrix~\cite{Ajt}
$A\in\Zq^{L\times n}$. For
$X\in\bits^L$, let $H(X)$ be the $D$-bit encoding of $A\transpose X$.
An equality $H(X)=H(X')$ for $X\ne X'$ gives
\[
       z=X-X'\in\{-1,0,1\}^{L}\setminus\{0\},\qquad A\transpose z=0.
\]
In particular $z$ has a unit coordinate even though $q$ is composite.

\begin{lemma}[One selected collision]\label{lem:collision}
An efficient experiment given all $N$ hash matrices may select at most
one user and one collision at that user. Let $P$ be the probability of
selection. There is a test with signed LWE-minus-uniform gap $d_c$ such
that
\begin{equation}\label{eq:collision}
      (1-\rho)P\le d_c+NL\epsilon,\qquad
      P\le \frac{A_*}{1-\rho}.
\end{equation}
\end{lemma}
\begin{proof}
Take all the matrices from a single instance of $NL$ rows. Do not use any
response until the selection has finished. Output zero if there is no
selection. Otherwise, at the selected user, output one if and only if
$|z\transpose b|_q\le\tau$. For implemented errors this always holds on
the LWE side since $z\transpose b=z\transpose e$ and $Lt=\tau$. On the
uniform side the inner product is uniform even conditionally on the
selection transcript, by the unit coordinate. Thus the conditional
acceptance probabilities are one and $\rho$, respectively. Selection
has the same mass $P$ on both sides because it never reads the responses.
The unconditional masses are $P$ and $\rho P$: a stopped run with no
selection contributes zero. Coupling the errors as before proves both
inequalities.
\end{proof}

The selector can inspect a whole transcript, or stop at a specified event.
There is no guess of an index, a pair of queries or the time of selection.

\step{Guessing an opening}
Fix the matrix. If a uniform $X\in\bits^L$ is seen only through $H(X)$,
the optimal probability of outputting $X$ is
\begin{equation}\label{eq:guess}
     \sum_{u\in\operatorname{im}H}
       \frac{|H^{-1}(u)|}{2^L}\frac{1}{|H^{-1}(u)|}
       =\frac{|\operatorname{im}H|}{2^L}\le 2^{D-L}.
\end{equation}
This is an average over the hash value, not a pointwise estimate for
every fiber. Giving independent side information or postprocessing the
hash does not increase the optimum.

For adaptively allocated openings, fix the history just before an
independent draw. For the estimate on this draw, stop immediately before
its first direct disclosure or use beyond its hash. If no guess for this
draw has yet been selected, output an arbitrary dummy guess. Up to the
stopping time the guess is a function only of the hash and independent
randomness, so~\eqref{eq:guess} bounds the chance of selecting and guessing
this opening before the stop. This is a joint event, not success
conditioned on selection. An unallocated position contributes zero.
Average over the history and sum over the deterministic allocation bound.
In each application
the experiment selects a single candidate \emph{before} testing whether
it equals the hidden opening.

\subsection{Bit encryption as a commitment}

We use the subset-sum form of Regev encryption~\cite{Reg} with our own
parameters. A genuine bit key $K=(C,y)$ consists of a uniform $C\in\Zq^{L\times n}$
and $y=Cv+e$ for an independent uniform $v\in\Zq^n$ and bounded errors.
For a bit $b$ and independent uniform $r\in\bits^L$, set
\begin{equation}\label{eq:bit}
 E_K(b;r)=(C\transpose r,\ y\transpose r+bq/2)\in\Zq^{n+1}.
\end{equation}
An opening supplies $(b,r)$; check binary membership and recompute the
tuple. For any $(a,z)$, output $\dec_v(a,z)=1$ precisely when the
representative of $z-v\transpose a$ in $[0,q)$ lies in $[q/4,3q/4)$.
For every binary $r$, $|e\transpose r|\le\tau<q/4$. Thus every valid
opening gives the decrypted bit, and decryption remains defined on tuples
without an opening. Both properties will be used in extraction.

\begin{lemma}[Uniform-key hiding]\label{lem:hiding}
Let $K$ now be uniform, including its response column. For a fixed $K$ let
$\delta_K$ be the distance from $E_K(0;r)$ to uniform on $\Zq^{n+1}$.
The distance is the same for bit one, and $\expect_K\delta_K\le\delta$.
\end{lemma}
\begin{proof}
Translation gives the assertion about bit one. Put $U=q^{n+1}=2^M$ and
write $p_K$ for the probability mass function of $E_K(0;r)$. Distinct
binary inputs have a difference containing a unit coordinate, so their
outputs coincide over the uniform key with probability $1/U$. Two
independent inputs coincide with probability $2^{-L}$. Hence
\[
 \expect_K\sum_z p_K(z)^2=2^{-L}+(1-2^{-L})/U.
\]
Subtract $1/U$ to obtain the expected squared Euclidean distance from
uniform. Cauchy--Schwarz on the output space and then on the key space
gives
\[
     \expect_K\delta_K\le\tfrac12\sqrt{U2^{-L}}
             \le 2^{-2n-1}=\delta,
\]
using $L\ge M+4n$.
\end{proof}

\step{Adaptive use}
For independent products one may sum the constituent distances, by
coupling one draw at a time. For an adaptive experiment first fix all
uniform keys. At any common history, the distance parameter of the user
chosen next is at most $\sum_{i=1}^N\delta_{K_i}$. Bound the probability
of any coupling failure over the whole run on this fixed key tape, and
only then average. This gives a factor $N\delta$ per occurrence, without
assuming an adaptively selected key is itself uniform.

\section{A two-response proof for local predicates}\label{sec:local}

A public statement specifies $V$ Boolean variables and $J$ predicates
$P_j$ of arities $1\le r_j\le3$. The ordered variable list $I_j$ may
repeat indices. An assignment $Y\in\bits^V$ is a witness when
$P_j(Y_{I_j})=1$ for every $j$. For now the public key contains a bit key
$K$ and an arbitrary public deterministic challenge function of the
statement and commitments. \secref{sec:pack} specifies that function.

\subsection{Commitments and checks}

In one repetition choose a uniform mask $m\in\bits^V$ and commit with
independent coins to each bit of the following arrays in order:
\begin{equation}\label{eq:tables}
 m,\qquad a=Y\oplus m,\qquad
 T_j[u]=P_j(u\oplus m_{I_j})\quad (u\in\bits^{r_j}).
\end{equation}
List predicates in index order and rows in lexicographic order with zero
before one. The array contains $C_0=2V+\sum_j2^{r_j}$ commitments. The
challenge specifies one of two checks; the verifier rejects any extra
opening.

\step{Challenge zero}
Open all mask and table commitments. Recompute every table entry from
the opened masks and the public predicate, checking~\eqref{eq:tables}.

\step{Challenge one}
Open the entire masked assignment $a$, then just the row $T_j[a_{I_j}]$
of each table. Require every selected entry to equal one. Repeated
indices in $I_j$ read the same bit of $a$ each time.

The prover prepares $M$ independent repetitions, computes the challenge
vector using all their commitments \emph{before} supplying any opening,
then responds at each repetition to the indicated bit. The proof consists
of all commitments followed by the requested responses in repetition and
array order. The verifier recomputes the challenge, checks all indicated
openings and applies the corresponding tests. An honest prover passes
both possible checks since $a_{I_j}\oplus m_{I_j}=Y_{I_j}$. Completeness
is perfect for any deterministic challenge function.

\subsection{Witness indistinguishability with selected openings}

\begin{lemma}\label{lem:wi}
Fix all public data in the uniform-key comparison, including the challenge
matrices. For any two satisfying assignments $Y,Y'$ of the same statement,
the proof distributions satisfy
\begin{equation}\label{eq:wi}
           \Delta(\Pi_Y,\Pi_{Y'})\le 2 C_0M\delta_K.
\end{equation}
\end{lemma}
\begin{proof}
Condition first on the assignment and all masks. Replace all commitments
together by independent uniform strings. This costs at most
$C_0M\delta_K$ before openings. To account for the response, use the
following conditional rule in \emph{both} distributions. For an opened
position with bit $b$ and commitment $z$, draw its coins uniformly from
\[
                  \{r\in\bits^L:E_K(b;r)=z\}.
\]
For an empty fiber use a fixed dummy output depending only on $(b,z)$.
Such a fiber never occurs in the original law. The statement and
commitments determine the challenge. Given also the fixed assignment
and masks, $a$ fixes every row opened on a one-response. The requested
positions therefore use no further information about the coins. Since
the coins were independent and each commitment uses only its own coins,
their conditional law factors over positions. The rule is exact in the
original law. Applying it to both distributions, without discarding
dummies or conditioning on acceptance, cannot increase the distance.
Averaging over the masks preserves the bound.

In the comparison law condition instead on the full vector of uniform
commitments. The challenge is now fixed and all masks remain independent
uniform. A zero-response reveals masks and tables independent of the
assignment. In a one-response $a$ is uniform, the selected row indices
are determined by $a$, and all their values are one. The conditional
coins, including possible dummies, depend only on these revealed bits and
the fixed commitments. The joint comparison law is therefore identical
for $Y$ and $Y'$. Apply the triangle inequality through that law.
\end{proof}

Conditional sampling here is only a way of comparing distributions. The
experiments at both ends are efficient, and the analysis does not sum
over the $2^M$ possible challenges.

\subsection{One disagreement suffices}

For a genuine $K$ with secret $v$, decrypt the mask and table commitments
in repetition $r$. Its predicted bit $f_r$ is zero if the decrypted bits
satisfy every table equation for every predicate $j$, and one otherwise.
This test needs neither the masked assignment nor any response.

\begin{lemma}[Extraction criterion]\label{lem:criterion}
If the verifier accepts and the challenge vector $c$ differs from the
predicted vector $f$, a satisfying assignment can be computed from the
proof, public data and $v$.
\end{lemma}
\begin{proof}
Choose a differing coordinate. An accepting zero-response opens the
masks and tables correctly, so its predicted bit must be zero. Thus the
only possible disagreement has challenge one and prediction zero. Let $a$
be the opened masked assignment and $m$ the decrypted mask there. Each
selected row decrypts to one by correctness on its opening. Prediction
zero says that the very same row equals
$P_j((a\oplus m)_{I_j})$ for each predicate $j$. Output $a\oplus m$.
No unopened commitment is required to possess a valid opening.
\end{proof}

\section{A public challenge from packed residues}\label{sec:pack}

We now construct a deterministic function of the commitments that ensures
the disagreement in Lemma~\ref{lem:criterion} after one change of key
distribution. The verifier computes it with no secret information.

\subsection{Keys and the projection identity}

The matrix $G\in\Zq^{(n+1)\times M}$ has columns $2^h e_j$, ordered by
coordinate $1\le j\le n+1$ and then by bit $0\le h<w$. Here $e_j$ is a
coordinate unit vector. For $z\in\Zq^{n+1}$ write $[z]\in\bits^M$ for its
canonical bit column, so $G[z]=z$. This identity is exact in $\Zq$.

\step{Real proof key}
Generate a genuine commitment key $K$ and independent uniform matrices
$B_1,\ldots,B_D\in\Zq^{(n+1)\times M}$. Publish them with $K$. The
commitment secret is not part of the user's secret key.

\step{Replacement distribution}
Keep the genuine $K$ and let $x\in\bits^D$ encode its secret $v$. Draw a
\emph{separate} uniform $s\in\Zq^n$. Generate $DM$ independent rows
conditional on $s$, each written as a column $(a,s\transpose a+\eta)$
using an implemented error. Arrange these columns in $D$ consecutive
matrices and add $x_iG$ to matrix $i$. With $\nu=(-s,1)$ as a column
vector, the resulting matrices satisfy
\begin{equation}\label{eq:projection}
    \nu\transpose B_i=x_i\nu\transpose G+\eta_i\transpose\pmod q,
        \qquad \|\eta_i\|_\infty\le t.
\end{equation}
The all-user comparison costs $A_*$ by Lemma~\ref{lem:blocks}, since
$DM/L=(n+1)/(4n)\le3/8$. The reduction generates $K,v$ itself, adds the
offsets and never needs $s$. Adding them to uniform columns preserves
uniformity even conditionally on $v$. Conversely, whenever we change $K$
to uniform for witness indistinguishability, the matrices are uniform
throughout and no knowledge of $v$ is needed.

\subsection{Public evaluation of a binary branching program}

Consider a finite acyclic program with public edges. Its internal nodes
read a bit of $x$ and take one of two edges, and its terminals are bits.
Fix an output weight $u\in\Zq^{n+1}$. Give a terminal of value $b$ the
vector $bu$. Process nodes once in reverse topological order. At a node
reading $x_i$ with child vectors $z_0,z_1$ assign the vector
\begin{equation}\label{eq:select}
                  z=z_0+B_i[z_1-z_0]\pmod q.
\end{equation}
In particular the verifier does not follow a secret branch.

\begin{lemma}[Pathwise error]\label{lem:path}
If at most $d$ bit queries occur on a path, the root vector $z$ for
program output $b(x)$ satisfies, under~\eqref{eq:projection},
\begin{equation}\label{eq:path}
        \nu\transpose(z-b(x)u)=E\pmod q,\qquad |E|\le dMt.
\end{equation}
\end{lemma}
\begin{proof}
At a node, substitution of~\eqref{eq:projection} gives
\begin{align*}
 \nu\transpose z
 &=\nu\transpose z_0+x_i\nu\transpose G[z_1-z_0]
                          +\eta_i\transpose[z_1-z_0]\\
 &=\nu\transpose z_{x_i}+\eta_i\transpose[z_1-z_0]\pmod q.
\end{align*}
The last summand has an integer representative of magnitude at most
$Mt$ because the digit column is binary. This deterministic bound holds
even when the children depend on the very same matrix. The terminal has
zero error. Induct along the selected path, adding at most $Mt$ per
query.
\end{proof}

Taking digits \emph{after} forming the residue difference makes the two
child terms collapse to the selected child exactly. Its prior error has
coefficient one. There is no factor for either the number of paths or the
fan-out of a shared continuation.

\subsection{A program for the predicted bit}

For a fixed commitment $(a,z)$, decryption uses the two high bits of
\begin{equation}\label{eq:decryptword}
    z+\sum_{j=1}^n\sum_{h=0}^{w-1}
       x_{j,h}(-a_j2^h\bmod q)\pmod q,
\end{equation}
where $x_{j,h}$ is bit $h$ of $v_j$. Their XOR is the indicator of the
interval $[q/4,3q/4)$. All coefficients of the secret bits are public.

Process columns from least to most significant. Let $S_h$ be the bit
of $z$ in column $h$ plus the sum of the selected coefficient bits in
that column. Compute it by querying all $D$ secret bits in coordinate
and bit order, even for a zero coefficient. Starting with $k_0=0$, emit
the low bit $b_h$ of $k_h+S_h$ and pass the quotient $k_{h+1}$ on division
by two. Since $S_h\le D+1$, the invariant $k_h\le D$ follows from
$k_h+S_h\le2D+1$. The identity $k_h+S_h=b_h+2k_{h+1}$ telescopes to
\[
  \sum_{h<u}2^h S_h=\sum_{h<u}2^h b_h+2^u k_u\qquad(0\le u\le w).
\]
Thus we may discard overflow and keep only the penultimate bit for the
final XOR. Unrolling the column, position, accumulator and saved bit
gives a polynomial-size acyclic program with at most $wD$ queries per path.

Within repetition $r$, scan predicates $j$ and their rows in order.
For each row decrypt its at most three mask bits, in argument order, and
its table bit. Compare the latter to the public predicate on the row
index unmasked by these bits. Return one on the first failure and zero
after the last successful comparison. Share the continuation for all
states that pass the same row.
The extra state stores only a constant number of bits besides the scan
indices. With at most eight rows per predicate and four decryptions per
row, a path uses at most
\begin{equation}\label{eq:depth}
                         d=32JwD
\end{equation}
queries. This is a depth bound for one path, not the verifier's work.
The verifier processes both children at every node of the public program.
The program computes only $f_r$, not verification of the resulting proof.

\subsection{Packing and the half-modulus shift}

For repetition $r$ use column $G_r$ of $G$ as the weight in~\eqref{eq:select}.
The $M$ root vectors $z_r$ lie in $\Zq^{n+1}$, whereas $c,f\in\bits^M$.
In the following sum $j$ ranges over repetitions, not predicates. Both
prover and verifier use the same rule in every distribution:
\begin{equation}\label{eq:packing}
      Z=\sum_{j=1}^M z_j\pmod q,\qquad c=[Z+\halfshift].
\end{equation}

\begin{proposition}[Extraction under replacement]\label{prop:extract}
For $M^2td<q/2$, under the replacement distribution every accepting
proof of a statement of the specified size yields a witness efficiently
given $v$. This holds simultaneously for all statements and commitments,
including under adaptive reuse of the key.
\end{proposition}
\begin{proof}
Sum~\eqref{eq:path} over the programs. For the predicted vector $f$,
\[
       \nu\transpose(Z-Gf)=E\pmod q,\qquad |E|\le M^2td.
\]
If $c=f$, the identity $Gc=Z+\halfshift$ and $\nu_{n+1}=1$ would give
$E=-q/2\bmod q$, contradicting the strict bound. Hence $c\ne f$.
Compute $f$ by decryption and apply Lemma~\ref{lem:criterion}. The proof
is deterministic for every key satisfying~\eqref{eq:projection}; the
extractor does not need the projection secret $s$.
\end{proof}

\step{Why half the modulus}
If the only information about $Z$ is $|\nu\transpose(Z-Y)|_q\le r$, a
shift $a$ excludes $Z+a=Y$ for all such $Z$ exactly when
$|\nu\transpose a|_q>r$. Necessity follows by taking $Z=Y-a$ if the
inequality fails; sufficiency follows by substitution. The shift in
\eqref{eq:packing} achieves the largest possible distance, $q/2$. This
explains the strict threshold without assuming that every vector allowed
by the scalar estimate can occur in an actual evaluation. No statistical
soundness claim for the original uniform matrices is needed.

\section{One-time certificates and a private tree}\label{sec:tree}

We need an alternative witness that the reduction can issue many times
but that is independent of every retained secret key. A public root
commits to two one-time verification keys. The reduction can extend it
lazily, using one leaf for each label. The same kind of one-time key also
binds a label to a particular payload. Every hash in this section uses
the matrix of the user in question.

\subsection{Banks, labels and payloads}

\step{One-time bank}
We use the paired openings of a Lamport--Diffie one-time signature
as described by Merkle~\cite{Merkle}. Sample $2D$ independent uniform
openings $X_{j,b}\in\bits^L$, indexed by
$1\le j\le D$ and $b\in\bits$. The public bank lists $H(X_{j,b})$ in
this order and has $2D^2$ bits. To certify $u\in\bits^D$, give the
$D$ openings $X_{j,u_j}$ in order. Verification compares each hash with
its indicated entry. Use a bank for only one digest and reuse the exact
same certificate if the digest is needed again.

\begin{lemma}[Bank comparison]\label{lem:bank}
An accepting digest and certificate at an unused bank, or a new accepting
pair at a used bank, determines a collision or a candidate guess of one
previously unissued opening. The position for the guess can be selected
without consulting the unissued openings.
\end{lemma}
\begin{proof}
At a used bank, if the digest is unchanged but the certificate differs,
compare the first changed opening with the one issued. Their hashes
coincide. If the digest differs, take the first differing bit and hence an
unissued position. At an unused bank take the position specified by the
first digest bit. In either of the latter cases compare the proposed
opening with the stored one only after selecting the position. A difference
is a collision and equality is an exact guess.
\end{proof}

Identify a bank by its occurrence: the user and tree address with bank
index, or the user and successful call that generated the label. Within
that occurrence $(j,b)$ identifies a position. Mark it issued as soon
as its opening is used in a certificate, even inside a private witness.
Reusing the certificate issues nothing new. Equal public bank strings
do not merge independent allocations. These identifiers are private
bookkeeping, not fields of a certificate.

\step{Labels}
A fresh label $F$ consists of a uniform $n$-bit nonce followed by the
public part of a fresh bank. Write
\[
                  h(F)=H(F\concat 0^{L-n-2D^2}).
\]
The padding fits since $n\le D$ and $L=4D^2$. The label's private bank
certifies a digest of the final payload, separate from the authorization
of $F$ by the tree.

\step{A variable-length digest}
For a tuple of binary components, concatenate the strings $1^{|v|}0v$
for its components $v$ in order. Denote the resulting injective encoding
by $u$. Read the stream $u1 0^{|u|}$ from left to right with accumulator
$a_0=0^D$. At bit $b_j$ set
\begin{equation}\label{eq:digest}
                  a_j=H(a_{j-1}\concat b_j\concat 0^{L-D-1}).
\end{equation}
The last accumulator is $\digest$ of the tuple. Payloads that are already
serialized as a single string are treated as one component.

These streams are suffix-free: the trailing zero count determines $|u|$
and thus the length of the entire stream. Given distinct payloads with
equal digests, trace backwards. As long as the two final hash inputs
coincide, both the previous accumulator and the last bit coincide. Before
either stream runs out, two distinct inputs must have equal hashes;
otherwise one stream would be a suffix of the other. The trace gives a
collision efficiently, including for different payload lengths.

\step{What is hashed}
The same $H$ serves all roles at a user. Its inputs are always $L$ bits;
the roles below describe their use, not additional tag bits.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Role & Input to $H$\\
\midrule
Signing secret or bank entry & One binary opening\\
Tree edge & The entire child object, including any leaf padding\\
Leaf authorization & The padded label in $h(F)$\\
Payload digest & One padded accumulator--bit pair in~\eqref{eq:digest}\\
\bottomrule
\end{tabular}
\end{center}
The signature payload is the two-component tuple $(m,\pi)$; encryption
uses the single serialized component $P$, including its count, slot order,
proof lengths and proofs. The label selects the certifying bank and is
part of the proof statement. We compare values at a particular logged
occurrence or exhibit distinct inputs with equal hashes. Neither argument
requires disjoint input ranges or independent hashes across roles.

\subsection{Authorization paths}

In the spirit of Merkle authentication~\cite{Merkle}, a single root
authenticates many one-time keys. Here the tree of depth $n$ uses
certificates on child hashes. An internal object is an ordered pair
of public banks, exactly $4D^2=L$ bits. A leaf object is one public bank
followed by $2D^2$ zeros. Honest key generation publishes only the root
object, discards its openings and never constructs a descendant.

The proof experiment keeps the root openings and allocates descendants
only when first visited. For an edge indexed by $b$ it uses bank $b$ of
the parent to certify the hash of the child object. It stores that object
and certificate and reuses both on every subsequent traversal. All newly
allocated banks have independent openings. To authorize $F$, visit the
next leaf in increasing binary order, starting at $0^n$, and certify $h(F)$
with its bank. The tree can thus authorize $2^n$ labels per user.

Serialize $W$ as the $n$ path bits, then $n$ pairs (child object, edge
certificate) from root to leaf, then the leaf certificate. Its length is
\begin{equation}\label{eq:tree-size}
                    R=n+nL+(n+1)DL.
\end{equation}
The verifier $\tree(F;W)$ starts at the public root. At each edge it checks
the certificate for the child hash against the bank selected by the next
path bit. It verifies the padding of the final object and checks its bank's
certificate on $h(F)$. No index or certificate outside $W$ is needed.

\begin{lemma}[First deviation]\label{lem:deviation}
At any point in the experiment, an accepting path for a label not yet
authorized at this user determines a hash collision or a candidate guess
as in Lemma~\ref{lem:bank}.
\end{lemma}
\begin{proof}
Follow the proposed indices, comparing with the tree log up to this point.
While all previous edges agree, the parent is the logged parent. At the
first unvisited edge the indicated bank is unused. At a visited edge,
a different child object with the same hash is a collision. A different
hash, or a different certificate for the same object, gives a new pair at
the parent bank. Lemma~\ref{lem:bank} handles these cases.

If all edges agree, the leaf has been used once, since visits allocate
complete paths. The current label differs from the earlier one. Equal
label hashes give a collision on the padded labels, and different hashes
give a new pair at the leaf bank. No comparison depends on what will be
authorized after the path is presented.
\end{proof}

\subsection{Costs across all users}\label{sec:allocation}

At most $N+nQ$ tree objects and $Q$ label banks are allocated across all
users and calls. An object needs at most $4D$ openings, a label bank $2D$.
This gives precisely the upper bound $R_*$ in~\eqref{eq:account}. Before
an opening is used in a certificate, it enters the experiment only through
its hash. A path or proof may later use an issued opening directly, but
the estimate for unissued positions stops before that use. The reductions
never return a private tree or a private label bank upon user disclosure.
Thus~\eqref{eq:guess} charges at most $R_*2^{D-L}$ for a selected exact
guess. All possible collisions from one selected deviation can be handled
by the single test of Lemma~\ref{lem:collision}.

Given the history on reaching successful call $j$, the fresh nonce
repeats a previous one with probability at most $(j-1)2^{-n}$. Summing
over calls across all users costs at most $p_*$. Without a repeat the
labels are distinct even if two public banks coincide. Tree depth affects
the opening count, not the advantage multiplier.

For the terminal tests S5 and E8 we stop on a repeat. The target
probability is at most the sum of three masses: a repeat before
classification, a selected exact guess, and a selected collision. The last
two include reaching classification without an earlier stop. We never
condition the opening law on the absence of repeats.

\section{The two relations and their size}\label{sec:relations}

Both statements include the user's hash matrix, root and a label $F$.
The proof key is external to the relation. We give circuit bounds to check
that the program depth in~\eqref{eq:depth} is small enough at the very
same modulus used for encryption and hashing.

\subsection{Disjunctive statements}

\step{Signature relation}
The additional public input is $u_0\in\bits^D$. Given $(X,W)$ of length
$p_S=L+R$, the test is
\begin{equation}\label{eq:srel}
               H(X)=u_0\quad\lor\quad\tree(F;W)=1.
\end{equation}

\step{Encryption relation}
Two bit keys $K_0,K_1$ and two bit ciphertexts $c_0,c_1$ are public. For
$(b,r_0,r_1,W)$ of length $p_E=1+2L+R$, the test is
\begin{equation}\label{eq:erel}
  \big(c_0=E_{K_0}(b;r_0)\ \land\ c_1=E_{K_1}(b;r_1)\big)
                 \quad\lor\quad \tree(F;W)=1.
\end{equation}
Honest provers use zeros for unused parts of either witness. In encryption
we use one instance per bit, all with the same label. Neither relation
contains the final digest, commitments or challenge computation. In
particular the size of a single statement does not depend on the message
length, and the proof does not verify itself.

\subsection{A uniform gate budget}

Fix one public deterministic compiler, uniform in $n$, for key generation,
proving, verification and extraction. Number the zero and one wires
first, then the witness bits in the displayed tuple order, then gate
outputs in emission order. Wire public bits to the constants. Use XOR,
AND, OR and NOT with fan-in at most two. Keep gates even on constant
inputs. Traverse loops by increasing index and use the following order
and bounds for both relations.

\step{Selected sums}
A sum modulo $2^w$ of $L$ words selected by binary variables uses at most
$6Lw$ gates. AND the words bitwise with their selectors and add to an
initially zero word by ripple carry. For addend bits $a,b$ and incoming
carry $c$, use
\[
  t'=a\oplus b,\qquad s=t'\oplus c,\qquad
  c'=(a\land b)\lor(t'\land c).
\]
For each output word process the $L$ addends in order. Emit the selector
ANDs first, then ripple from low to high, emitting the two XORs, the
two ANDs in displayed order and the OR at each bit. Start each carry
at zero and discard overflow. A hash
costs at most $6LD$ gates. Each bit encryption costs at most $6LM+1$,
using one XOR with the message bit on the high bit of the last word.

\step{Paths and comparisons}
Allow $n$ child hashes, one label hash, $(n+1)D$ hashes of certificate
openings and one extra hash for~\eqref{eq:srel}. At an internal node each
of $D^2$ output bits to be checked is compared with one of four bank bits,
selected by the edge and digest bits. Three two-way multiplexers suffice.
Each uses one NOT, two ANDs and one OR. Another XOR, NOT and AND with the
running result give at most $15$ gates per comparison. The leaf uses no
more. Allow two gates per padding bit, three per hash or ciphertext
equality bit, and ten gates for the final logic. Start each running
conjunction at one, keeping the tree and ordinary branch separate until
the final disjunction.

Emit the ordinary branch first, in slot order for encryption, comparing
each result in serialization order by XOR, NOT and conjunction. Then
process each edge from the root down, followed by the padding check
(NOT and conjunction per bit) and the leaf certificate. For each
certificate compute the certified digest first, then hash and compare
each opening in position order. Select by digest bit in bank zero and
bank one, then by edge bit; at a leaf use just the digest selector.
Each selector emits the negation of the control, the zero and one
products, then their disjunction. Emit the final branch OR last.

In total, the gate count is at most
\begin{equation}\label{eq:budget}
\begin{aligned}
  &6LD\big(2+n+(n+1)D\big)+12LM+2\\
  &\qquad +15(n+1)D^2+2L+3D+6M+10
               \ \le\ g:=64nD^2L.
\end{aligned}
\end{equation}
Indeed $2+n+(n+1)D\le3nD$. In units of $nD^2L$, the hash term is at most
$18$, the encryption term $12LM+2$ at most $2$, the tree comparisons at
most $1$, and the remaining terms at most $1$, by $M\le2D$, $D\ge256$
and $L=4D^2$. This gives slack even when both branches' estimates are
included for each circuit.

\subsection{Local predicates and proof length}

Pad to exactly $g$ gates with unused ANDs on the zero wire, retaining the
designated output. Give each gate an output variable and a ternary
predicate testing its two inputs and output, in that order. For a unary
gate use the zero wire as the ignored second input. List gate predicates
in gate order, then three unary predicates fixing zero, fixing one and
requiring the designated output to be one, respectively. This describes a
fixed compilation into the format of \secref{sec:local}. An input witness
extends by forward evaluation to a satisfying assignment. Conversely,
induction in gate order forces every output of any satisfying assignment
to be correct, so its input variables supply a witness to the relation.

For $j\in\{S,E\}$ we obtain the counts
\begin{equation}\label{eq:counts}
 \begin{aligned}
 J&=g+3, & V_j&=p_j+g+2\le2g,\\
 C_j&=2V_j+8g+6\le13g.
 \end{aligned}
\end{equation}
Here $p_S<p_E$ and $p_E+2\le4nDL\le g$ by~\eqref{eq:tree-size}. Each
ternary predicate has eight entries and the three unary predicates have
six altogether.

\step{Proof parsing}
For relation $j$, read all $MC_j$ commitments of $M$ bits each in
repetition and array order. Recompute $c$ before reading any response.
For each repetition consume exactly $V_j+8g+6$ openings on zero (mask,
then tables), or $V_j+J$ on one (all of $a$, then one row per predicate
as indexed by $a$). Each opening is the bit followed by its $L$ coin
bits. Neither the challenge nor row indices are transmitted. Reject
truncation, leftover bits and any failed check. Even opening every
commitment would add only $1+L$ bits per position, so a proof has at most
$MC_j(M+1+L)$ bits. A proof key needs $LM$ bits for $K$ and $DM^2$ bits
for the evaluation matrices. Generation, public evaluation, verification
and extraction all take polynomial time in the parameter and input sizes.

\subsection{Checking the modulus}\label{sec:margin}

By~\eqref{eq:basic}, $n\le B$, $g=64nD^2L$ and $J=g+3$ imply
\[
     g\le2^{20}B^9,\qquad J\le2^{21}B^9,\qquad
     d=32JwD\le2^{32}B^{12}.
\]
Using $M\le16B^2$ and $t=2B^4$ now gives
\begin{equation}\label{eq:margin}
       M^2td\le2^{41}B^{20},\qquad
       \frac{2M^2td}{q}\le\frac{2^{42}}{B^{12}}\le\frac1{64}.
\end{equation}
The last inequality uses only $B\ge16$. Thus the strict hypothesis of
Proposition~\ref{prop:extract} holds for both relations for every $n\ge2$.
The estimate includes repetition and tree verification. There is no
larger modulus implicit in the public evaluation rule.

\section{Stateless randomized strong signatures}\label{sec:sign}

\subsection{Algorithms}

\step{Key generation}
Draw an independent hash matrix $A$, root openings and a real proof key.
Form the root under the hash defined by $A$. Sample an independent uniform
$X\in\bits^L$ and set $u_0=H(X)$. Publish $A$, the root, the proof key
and $u_0$. Keep only $X$ and public information. Neither the root openings
nor the proof secrets are retained.

\step{Signing}
Generate a fresh label $F$ and its private bank. Produce a proof $\pi$ of
\eqref{eq:srel} for $F$, using $(X,0^R)$ as the input witness. Use the
label bank to certify $\digest(m,\pi)$ and call the certificate $\gamma$.
Return
\[
                         \Sigma=(F,\pi,\gamma).
\]
The label and certificate have fixed lengths $n+2D^2$ and $DL$,
respectively; the intervening string must be exactly one canonical proof.
No data from this invocation are retained.

\step{Verification}
Read $F$ from the fixed prefix and $\gamma$ from the fixed suffix,
rejecting overlap. Parse and verify the entire middle field as one proof
for $F$ under the public key. Check $\gamma$ on the recomputed digest
of the message and those exact proof bits against the bank in $F$.
Accept exactly when parsing and both checks succeed.

Correctness follows from the first branch of~\eqref{eq:srel}, perfect
completeness of the proof and correct certification. For any fixed key
pair and message, flip the first nonce bit on an honest signing tape and
rerun the algorithm. This permutation preserves the uniform tape law and
has no fixed point. The two outputs both verify and always differ because
they include the nonce. This gives a direct failure of uniqueness even
when the signing key is held fixed. It does not require that two fixed
distinct signature strings be indistinguishable.

\subsection{Changing the signing witness}

\step{Hybrid games and per-hop advantage losses}
Both reductions start with a real key, make the proof commitment key
uniform, switch to path witnesses and restore the genuine key. Signatures
then require extraction at the final output. Encryption first changes the
nonretained slot on each side, then compares the two mixed games. Only
the side-zero disagreement event requires extraction.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Hop & Change or comparison & Bound per hop\\
\midrule
S1, S3 & Make $K$ uniform; restore it & $A_*$\\
S2 & Change signing witness & $2C_S M QN\delta$\\
S4 & Change evaluation matrices & $A_*$\\
S5 & Classify a win & $A_* /(1-\rho)+(N+R_*)2^{D-L}+p_*$\\
\midrule
E1, E3 & Make $K$ uniform; restore it & $A_*$\\
E2 & Change challenge witnesses & $2C_E M\ell QN\delta$\\
E4, E6 & Replace and restore $K_{1-\beta}$ & $A_*$\\
E5 & Switch plaintext in slot $1-\beta$ & $2\ell QN\delta$\\
Middle & Pair the mixed games & $\Pr_{\midgame_0}[\event]$\\
E7 & Change evaluation matrices & $A_*$\\
E8 & Classify first disagreement & $A_* /(1-\rho)+R_*2^{D-L}+p_*$\\
\bottomrule
\end{tabular}
\end{center}
Count E1--E6 once on each side. E7 and E8 together bound the middle
row; they are not added to it. S5 and E8 are terminal tests, not new
oracles. The two tables below give row counts, and \secref{sec:combine}
gives the signs for these same comparisons.

\step{Signature comparisons}
We prove~\eqref{eq:sig}. At each computational comparison before the
last, test the winning event in Definition~\ref{def:sig}; it is decidable
from the public keys, game log and adversary output. Make the following
changes across all users. A row count is the total size of a single LWE
instance, not a count per oracle call.

\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Step & Change or test & Rows & Cost\\
\midrule
S1 & Replace proof commitment keys by uniform keys & $NL$ & $A_*$\\
S2 & Use a path witness for each signature & --- & $2C_S M QN\delta$\\
S3 & Restore genuine proof commitment keys & $NL$ & $A_*$\\
S4 & Replace evaluation matrices as in~\eqref{eq:projection} & $NDM$ & $A_*$\\
S5 & Test the selected hash collision & $NL$ & $A_* /(1-\rho)$\\
\bottomrule
\end{tabular}
\end{center}

\step{S1 and S3}
The evaluation matrices remain uniform during these comparisons. The
signing and verification algorithms use only the public commitment key,
and the reduction generates all $X_i$ locally. The experiment may keep
the independent root openings from the start without changing any public
value. Both directions follow from Lemma~\ref{lem:blocks}.

\step{S2}
Keep an invisible tree on each side of the comparison. At a common history
generate the same label and visit the same next leaf. Both $(X,0^R)$ and
$(0^L,W)$ satisfy the statement for that label. Conditional on the keys
and the common auxiliary data, Lemma~\ref{lem:wi} bounds the distance
between proofs by $2C_SM\delta_K$. Couple the proofs, and on agreement
produce the same final certificate with the same bank. The signing log,
adversary state and all future choices then agree until a coupling
failure. Using the fixed-key argument of \secref{sec:tools} for at most
$Q$ proofs gives the stated cost. This reasoning works also for signatures
at users whose secrets have already been disclosed. Only the coupling,
not either endpoint experiment, need be inefficient.

\step{S4}
The reduction generates the genuine proof commitment keys itself and
knows their secrets. It can add the offsets of~\eqref{eq:projection} to
the supplied columns. By Lemma~\ref{lem:blocks} this changes the winning
probability by at most $A_*$. All disclosures, even after many signatures,
still return the original $X_i$. No key is reserved for a forgery.
The experiment can answer disclosures at all $N$ users; only a winning
run necessarily leaves at least one user undisclosed.

\subsection{Classifying a winning output}

For S5 take the hash matrices from one LWE instance, using none of its
responses during selection. Generate genuine proof keys and replacement
matrices locally. Stop on a nonce repeat, at cost $p_*$. A repeat or a
nonwinning output selects no collision. For a winning output
$(i,m,(F,\pi,\gamma))$ reached without a repeat, consult only user $i$'s
log. The guess and collision bounds below include reaching this point.

\step{A previously signed label}
Its bank certified one payload. If $(m,\pi)$ changed but the digest did
not, the reverse trace of~\eqref{eq:digest} gives a collision. If the
digest changed or the certificate changed on an unchanged digest, apply
Lemma~\ref{lem:bank}. In the remaining case the entire pair is a replay,
which cannot win. This is where authenticating $\pi$ in addition to the
message gives strong rather than ordinary unforgeability.

\step{A fresh local label}
By Proposition~\ref{prop:extract} and~\eqref{eq:margin}, extract a
satisfying assignment and read its inputs $(X',W)$. Test the ordinary
branch first, even if both hold. If $H(X')=u_0$,
compare $X'$ with the stored $X_i$: a difference gives a collision and
equality an exact guess. Otherwise $\tree(F;W)=1$, and
Lemma~\ref{lem:deviation} supplies a collision or a candidate guess of an
unissued opening. A label previously seen only at another user is fresh
in this case.

After S2 an uncorrupted user's $X_i$ affects the experiment only through
$u_0$. To bound an exact guess, stop the estimate for that $X_i$ before
disclosure; a winning user is never disclosed. Equation~\eqref{eq:guess}
therefore costs at most $N2^{D-L}$ for the signing keys, in addition to
the $R_*2^{D-L}$ cost for bank positions in \secref{sec:allocation}.
All collision cases are alternative outcomes of one selection and use
Lemma~\ref{lem:collision} just once. Including the three ordinary changes,
we obtain
\[
 \Pr[\win]\le 3A_*+2C_SMQN\delta+
      \frac{A_*}{1-\rho}+(N+R_*)2^{D-L}+p_*.
\]
This is~\eqref{eq:sig}. The increasing leaf index and every path used in
this proof belong to the experiment, not to the signer.

\section{Multi-user, multi-challenge IND-CCA2 encryption}\label{sec:encrypt}

\subsection{Algorithms}

\begin{samepage}
\step{Key generation}
As for signatures, generate $A$, a root and a real proof key, but omit
$X$ and $u_0$. Publish these three objects followed by two independent
genuine bit keys $K_0,K_1$ with respective secrets $v_0,v_1$. At user
$i$ draw a fresh fair selector $\beta_i$. Retain only public data and
$(\beta_i,v_{\beta_i})$, discarding the other decryption secret, all
proof secrets and all root openings.
\par
\end{samepage}

\step{Encryption}
Generate one fresh label $F$ and its bank. For each message bit $b$ in
order, choose fresh independent $r_0,r_1\in\bits^L$, form
\[
            c_0=E_{K_0}(b;r_0),\qquad c_1=E_{K_1}(b;r_1),
\]
and make a fresh proof $\pi$ of~\eqref{eq:erel} with witness
$(b,r_0,r_1,0^R)$. Use the same label in every statement. For a message of
$h$ bits, the payload $P$ starts with $1^h0$, followed by $h$ records
\[
                     c_0\concat c_1\concat 1^{|\pi|}0\concat\pi.
\]
Each bit ciphertext has fixed length $M$. Treat $P$ as one component
and certify $\digest(P)$ with the label bank. Return $(F,P,\gamma)$
where $\gamma$ is this certificate. For the empty message $P=0$ is the
single count terminator. There are no records but the digest is still
certified.

\step{Decryption}
Read the fixed-length label, then the unary count. For each record read
the two $M$-bit slots in order, the unary proof length and exactly that
many proof bits. Require exactly $DL$ bits for the final certificate.
Check the certificate on $\digest(P)$ and verify every proof in its
declared field. Any parsing or verification failure returns $\bot$.
Only then concatenate the decryptions of slot $\beta_i$ in record order;
the empty list returns the empty string. The public checks are identical
for both slots. Every honest
record satisfies the common-bit branch of~\eqref{eq:erel}, and both slots
decrypt to the message bit for every choice of coins by~\eqref{eq:bit}.
This proves perfect correctness, including for the empty list.

\subsection{Moving from a real side to mixed challenges}\label{sec:sides}

Fix the game side $d\in\bits$. Compare output-one probabilities in the
following sequence of full adaptive experiments. Changes concern all
users at once; each experiment maintains the exact same oracle exclusions
of Definition~\ref{def:enc}. The evaluation matrices remain uniform
throughout this sequence.

\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Step & Change on side $d$ & Rows & Cost\\
\midrule
E1 & Make proof commitment keys uniform & $NL$ & $A_*$\\
E2 & Use paths in all challenge proofs & --- & $2C_E M\ell QN\delta$\\
E3 & Restore genuine proof commitment keys & $NL$ & $A_*$\\
E4 & Make nonretained bit keys uniform & $NL$ & $A_*$\\
E5 & Encrypt $m_{1-d}$ in nonretained slots & --- & $2\ell QN\delta$\\
E6 & Restore genuine nonretained bit keys & $NL$ & $A_*$\\
\bottomrule
\end{tabular}
\end{center}
After E6 the comparison of output bits reduces to a single event in
$\midgame_0$. E7 tests that event on $NDM$ rows; E8 reserves $NL$ rows
for one selected collision (\secref{sec:disagree}).

\step{Computational changes}
For E1 and E3 generate both bit keys locally. For E4 and E6 sample the
selectors first and generate the retained keys and secrets locally. Every
secret that could be requested is available. The reduction can decrypt
every legal query, using the retained slot after the public checks, even
if two ciphertexts are inconsistent. It needs no guarantee of agreement
under a uniform bit key. Each of these four comparisons costs $A_*$ by
Lemma~\ref{lem:blocks}.

\step{Witness change E2}
Allocate one leaf per challenge, even for an empty message. Use the same
path $W$ for every bit proof of that challenge. On the two sides of E2
the same public statements admit both witnesses. By the argument for S2,
at most $\ell Q$ applications of Lemma~\ref{lem:wi} cost
$2C_E M\ell QN\delta$ after averaging over the key tape. All subsequent
proofs use the tree branch and set every unused witness bit to zero.

\step{Plaintext change E5}
The path authorizes only the label. It therefore remains a valid witness
regardless of the two bit ciphertexts. For the fixed uniform key of the
nonretained slot, encryptions of any two bits have distance at most
$2\delta_K$ by comparison through uniform. Couple the affected bit
ciphertexts; on agreement, the proof and certificate distributions are
identical postprocessing because the proof now uses only the path witness.
Up to the first coupling failure, the transcripts, challenge logs,
exclusions and future choices agree. The adaptive estimate of
\secref{sec:tools} gives $2\ell QN\delta$. In particular the witness does
not contain the coins of the ciphertext whose distribution is changed.

Write $\midgame_d$ for the experiment after E6. Both bit keys are now
genuine. At a challenged user $i$, slot $\beta_i$ receives $m_d$ and the
opposite slot receives $m_{1-d}$. Equivalently, the slot assigned $m_0$
is $\beta_i\oplus d$.

\subsection{One middle comparison for adaptive challenges}

Let $\event$ mean that the two slots give different answers to some
legal decryption query. Public rejection is common to both slots. Include
queries before any challenge and queries at users never challenged.

\begin{lemma}[Transcript involution]\label{lem:middle}
The mixed experiments satisfy
\begin{equation}\label{eq:middle}
 \big|\Pr[\midgame_0=1]-\Pr[\midgame_1=1]\big|
                         \le \Pr_{\midgame_0}[\event].
\end{equation}
\end{lemma}
\begin{proof}
Include both decryption secrets on the private tape. Draw the selectors
as independent fair bits, independently of all other tapes and the side.
In particular, allocate encryption coins in public slot order. For a run
outside $\event$, let $T$ be the final set of successfully challenged
users. Change the side and replace the selectors by
\[
                \beta'_i=\beta_i\oplus \mathbf 1_{\{i\in T\}}.
\]
Keep every other coin fixed, including the adversary's coins. We show
inductively that replay produces the same transcript.

The public keys are independent of the selectors. On a forbidden call,
the common history gives the same rejection and leaves the successful-call
logs and sets unchanged. This includes either forbidden order of challenge
and disclosure. Consider now successful calls. At a disclosure the
queried user is outside $T$, so the answer is identical. At a challenge the
queried user is in $T$ and $\beta'_i\oplus(1-d)=\beta_i\oplus d$, so
the same plaintext goes to each public slot. Paths, proofs and final
certificates also coincide. The exclusions are determined by the common
history. Malformed ciphertexts fail the same public checks. At each
legal decryption the original run had equal answers under
both slots. The keys and query are unchanged, so the actual answer is
unchanged even if the user will only be challenged later. These facts
preserve the history through the next call and hence through termination.

In the replay, the event remains absent and the final set is again $T$.
The map is thus an involution between the good runs on the two sides. It
preserves probability pointwise: every selector vector has the same
prior mass and all other coins stay fixed. We do not condition the
selectors on $T$. The good runs have equal total mass and equal joint
mass with output one. Thus the bad runs also have a common total mass,
namely $\Pr_{\midgame_0}[\event]$. Both remaining output-one masses lie
between zero and this value, proving~\eqref{eq:middle} without summing
two disagreement probabilities.
\end{proof}

The final set $T$ is used in a bijection of completed runs, not guessed
online. The argument does not require that the orientation of a mixed
challenge be hidden: the orientation is preserved pointwise.

\subsection{Bounding the first legal disagreement}\label{sec:disagree}

\step{E7: substitute evaluation matrices}
In $\midgame_0$ alone, replace the uniform evaluation matrices by those
of~\eqref{eq:projection}. The reduction generates the proof commitment
secrets and both encryption secrets locally, so it can test $\event$
itself by computing both answers on each legal query. This costs $A_*$
using $NDM$ rows. It is important that the tested event is efficiently
observable without the hidden projection secret.

\step{E8: select one collision}
In the resulting experiment take all hash matrices from $NL$ LWE rows,
generating all other data locally. Reserve the responses for the final
test. Stop on a repeated challenge nonce, at cost $p_*$, or at the first
legal disagreement. Only a disagreement reached before a repeat can
select a guess or collision; all other runs contribute zero to those
two masses. Public verification must have succeeded and the list must
be nonempty. Compare the label with challenges issued \emph{so far at
this user}.

\step{Previously issued label}
Legality excludes the identical full challenge ciphertext. By canonical
parsing, the payload or certificate must differ. A changed payload with
unchanged digest gives a collision by~\eqref{eq:digest}. Otherwise the
new digest or changed certificate gives the comparison of
Lemma~\ref{lem:bank}. This includes modifications confined to a proof or
its position in the list.

\step{A fresh local label}
Choose the first record whose two decrypted bits differ. Extract a witness
for that record by Proposition~\ref{prop:extract}. The common-bit branch
of~\eqref{eq:erel} is impossible: valid binary openings under two genuine
keys would force both answers to equal the common bit. The assignment
therefore contains a valid authorization path. Apply
Lemma~\ref{lem:deviation} to the log at this instant. A label used only
under another public key is fresh here. Later challenges or corruptions
cannot affect this classification.

In either case, disclosing a selector and its decryption secret exposes
neither a tree bank nor a private challenge bank. Until an opening is
issued, answers and proofs depend on it only through its public hash.
The stopping argument of \secref{sec:allocation} therefore applies even at
corrupted users. Together with Lemma~\ref{lem:collision}, E7 and E8 give
\begin{equation}\label{eq:disagree}
 \Pr_{\midgame_0}[\event]
   \le A_*+\frac{A_*}{1-\rho}+R_*2^{D-L}+p_*.
\end{equation}
Before a user's first disclosure or challenge, a decryption on which the
slots agree reveals nothing about its selector. An actual disclosure
reveals the selector itself. Neither case requires assuming independence
of that bit from a completed adaptive transcript.

\step{A separate observation about the real game}
The mixed-game proof does not need a disagreement bound in the real
game. One can obtain the same bound there by first changing the evaluation
matrices as in E7, then keeping the tree empty in E8. Honest challenges
use the common-bit witness, so the first edge of any fresh authorization
meets an unused root bank. Issued labels still use the payload comparison.

\subsection{Adding the costs}

Traverse E1--E6 on each side of~\eqref{eq:middle}. This gives eight
ordinary comparisons and total statistical cost
$4(C_E M+1)\ell QN\delta$. Equation~\eqref{eq:disagree} adds just one
ordinary comparison and one collision test. In total,
\[
 \adv_{\rm CCA2}\le 9A_*+\frac{A_*}{1-\rho}
        +4(C_E M+1)\ell QN\delta+R_*2^{D-L}+p_*.
\]
This proves~\eqref{eq:enc} and completes the security reductions of
Theorem~\ref{thm:main}. There is no multiplier for the number of
decryptions. The experiment proves true disjunctions on mixed challenges
and invokes extraction only in the replacement distribution.

\section{A finite sampler for the Gaussian option}\label{sec:gaussian}

For the Gaussian version we must distinguish perfect correctness for the
implemented distribution from the LWE comparison with unbounded errors.
Put $G_0=B^4=\sigma^2$. We describe the sampler for every integer
$G_0\ge16$; the smallest value in~\eqref{eq:params} is $65{,}536$.

\begin{proposition}\label{prop:sampler}
There is a polynomial-time sampler using exactly $16G_0$ fair bits with
support in $[-G_0,G_0]$ and total variation distance at most $2^{1-4G_0}$
from the integer law proportional to $\exp(-\pi x^2/G_0)$.
\end{proposition}
\begin{proof}
We give explicit precision bounds for every rounding step.

\step{Bounding the tails}
For $x>G_0$ the unnormalized weight is at most $2^{-4x}$ since $\pi>3$
and $\exp(3)>16$ by summing the exponential series through degree four.
The normalizer is at least one. Summing the geometric bound on both tails
shows that truncation to $[-G_0,G_0]$ costs at most
$(2/15)2^{-4G_0}$ in total variation.

\step{Approximating the exponent}
For $a=1/2,1/3$ take the first $16G_0$ terms of
\[
 \arctan a=\sum_{j\ge0}\frac{(-1)^j a^{2j+1}}{2j+1},\qquad
 \pi=4\big(\arctan(1/2)+\arctan(1/3)\big).
\]
The series follows by integrating the geometric series for $1/(1+a^2)$.
The tangent addition formula gives the second identity since the angles
are positive and their sum lies in the first quadrant. The first two
terms as lower bounds and first terms as upper bounds give
$505/162\le\pi\le10/3$.
The alternating remainder bounds the combined error by
$8\cdot2^{-32G_0}$. Round down to $32G_0$ fractional binary places and
clip to $[3,4]$, obtaining $\widehat\pi$. For $|x|\le G_0$ put
$y=\widehat\pi x^2/G_0$. Then
\[
  0\le y\le4G_0,\qquad
  |y-\pi x^2/G_0|\le 9G_0 2^{-32G_0}\le 2^{-16G_0}.
\]
On this interval the absolute derivative of $\exp(-y)$ is at most one.

\step{Approximating each weight}
For $m=64G_0$, evaluate the degree-$(m-1)$ Taylor polynomial of
$\exp(-y)$ exactly over the rationals. The remainder is bounded by
\[
     \frac{(4G_0)^m}{m!}\le
     \left(\frac{4\mathrm e G_0}{m}\right)^m
     \le (3/16)^m<2^{-128G_0}.
\]
Here $\mathrm e^m\ge m^m/m!$ and $\mathrm e<3$ by the exponential series:
$1/j!\le2^{1-j}$ for $j\ge2$, strictly for $j\ge4$. Clip the approximate
weights to $[0,1]$. The weight at zero remains one. All powers and
factorials have polynomially many factors of polynomial bit length, and
the number of sums and normalizations is polynomial. The bit complexity
is polynomial in $G_0$ and hence in $n$, not necessarily in $\log G_0$.

\step{Normalization and sampling}
The total variation distance after normalization is at most the sum of
the absolute weight errors. Indeed, first divide both lists by the exact
sum, which is at least one. Adjusting the second list to unit mass then
costs in sum norm no more than the first difference.

Order the support from $-G_0$ to $G_0$. Let $F_x$ be the resulting
normalized cumulative probability through $x$ and set
$t_x=\lfloor 2^{16G_0} F_x\rfloor$, with $t_{-G_0-1}=0$ and
$t_{G_0}=2^{16G_0}$. Return $x$ if the uniform $16G_0$-bit integer lies
in $[t_{x-1},t_x)$. Empty intervals receive no integer. These intervals
partition the entire range, so there is no resampling. Rounding both
endpoints down changes each mass by at most $2^{-16G_0}$. The total
distance is at most
\[
        2^{-4G_0}+3(2G_0+1)2^{-16G_0}\le2^{1-4G_0}.
\]
The linear-versus-exponential inequalities hold at $G_0=16$ and improve
at every increment, since the linear factors grow by less than two.
\end{proof}

All implemented errors have magnitude at most $G_0\le t$. Only the LWE
endpoints of the computational comparisons need the sampler discrepancy;
it is already included in $A_*$.

\section{Combining comparisons in one execution}\label{sec:combine}

Theorem~\ref{thm:main} bounds the advantage using a maximum over a short
list of tests. We can instead choose one comparison before running the
adversary. To avoid estimating the signs of unknown gaps, we work with
oriented telescoping sums.

\begin{corollary}\label{cor:mix}
Let $b=3$ for signatures and $b=9$ for encryption. In~\eqref{eq:sig}
and~\eqref{eq:enc} the entire computational and implementation term
$(b+1/(1-\rho))A_*$ can be replaced by
\begin{equation}\label{eq:combined}
          \frac{511b+512}{511}\big(a_{\rm mix}+NL\epsilon\big).
\end{equation}
For signatures $a_{\rm mix}$ is the advantage of one randomized test.
For encryption it is the larger advantage of two signed versions, one
for each direction of the final probability difference. Each test uses
one instance of $NL$ rows and invokes the adversary at most once.
\end{corollary}
\begin{proof}
Write each ordinary computational difference as a signed LWE-minus-uniform
output gap, complementing the output bit to reverse an orientation. For
signatures telescope from the real winning probability to the final one.
For encryption telescope from side zero to its mixed experiment, apply
\eqref{eq:middle}, then telescope backwards on side one. Genuine to
uniform has sign $+$ and the reverse has sign $-$.
\par\nopagebreak
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Experiment & Comparisons in listed order & Orientations\\
\midrule
Signatures & S1, S3, S4 & $+,-,-$\\
Encryption, side zero & E1, E3, E4, E6 & $+,-,+,-$\\
Encryption, side one & E1, E3, E4, E6 & $-,+,-,+$\\
Disagreement in $\midgame_0$ & E7 & $-$\\
Collision & S5 or E8 & $+$\\
\bottomrule
\end{tabular}
\end{center}
\nopagebreak\noindent
For the opposite encryption difference reverse just the two side rows.
The middle event is still bounded in $\midgame_0$ and hence E7 is still
negative. The collision test has positive orientation by the signed
inequality in~\eqref{eq:collision}. The implementation discrepancy adds
at most $NL\epsilon$ per comparison before its coefficient is applied.

Let the oriented gaps be $d_1,\ldots,d_b$ and the collision gap $d_c$.
Put $h=q-(2\tau+1)$ and $H_0=bh+q$. Assign weight $h$ to each ordinary
comparison and $q$ to the collision test. Put $r=\lceil\log_2 H_0\rceil$.
Draw independent uniform $r$-bit integers until the first value below
$H_0$, allowing at most fifteen trials. On total failure output zero
without running the adversary; this branch contributes zero to the gap.
Success has probability $p=1-(1-H_0/2^r)^{15}\ge1-2^{-15}$. Conditional
on success the accepted integer is uniform in $[0,H_0)$; its mass at
each value before conditioning is $p/H_0$. Consecutive intervals of the
prescribed lengths select the test. Ignore unused challenge rows. The
resulting signed gap is
\[
            \frac{ph}{H_0}\left(\sum_{j=1}^b d_j+
                                     \frac{d_c}{1-\rho}\right).
\]
The parenthesis is exactly the computational part of the oriented upper
bound, since $q/h=1/(1-\rho)$. Taking an absolute value only now bounds
this part by $H_0 a_{\rm mix}/(ph)$. The coefficient on the implementation
error is $H_0/h$. For $b\in\{3,9\}$, using $\rho<1/1024$ and cross
multiplication gives
\[
     \frac{H_0}{h}\le\frac{H_0}{ph}
       \le\left(b+\frac{1024}{1023}\right)\frac{32768}{32767}
       <\frac{511b+512}{511}.
\]
Indeed the last cross-product difference is
$(511b+512)\cdot1023\cdot32767-511(1023b+1024)\cdot32768$.
It equals $14{,}685{,}181$ for $b=3$ and $11{,}548{,}663$ for $b=9$,
giving caps $2045/511$ and $5111/511$, respectively. This proves
\eqref{eq:combined} without scaling the other statistical terms. The
trials select only the comparison index. Neither encryption orientation
is chosen from observed data: we bound the two directions separately
and take the larger advantage.
\end{proof}

\section{Scope and reproducibility}\label{sec:verify}

The coefficients in~\eqref{eq:factors} concern the decision advantage at
the stated dimension, modulus, error law and sample count. In particular,
the bounds do not turn the proof sizes of \secref{sec:relations} into
practical parameters. The proof mechanism gives the selective-opening
witness indistinguishability of Lemma~\ref{lem:wi} and the
replacement-distribution extraction of Proposition~\ref{prop:extract}.
We do not use a simulator for statements without witnesses.

The accompanying \texttt{verify.py} uses only integers and exact rational
arithmetic from the Python standard library. Running
\texttt{python3 -I -B -W error verify.py} recomputes 1,877 records in 36
tables without writing any files. The
optional \texttt{-{}-json} argument prints the records to standard output.
The checks include independent row distributions, commitment moments and
conditional openings, carry propagation, packed evaluation, local
predicate checks, authentication paths, digest framing and adaptive
transcripts. They also check the circuit and parameter inequalities,
sampler estimates and signed comparison weights. The integrated proof
example uses reduced dimensions and a specialized Boolean relation.
Some records report derived sizes and costs rather than independent
assertions. The hybrid costs are entered separately, not read from the
paper; the count check concerns totals, not every table's contents.
These finite checks complement the asymptotic reductions; they do not
certify universal security or establish the LWE assumption.

\subsection*{Formalization}
The companion archive \texttt{TightPlainLWE.tar.gz} contains a Lean~4 formalization (91 modules, single exported root \texttt{TightPlainLWE.multiUserSecurity}) covering the finite-dimensional games, selective-opening witness indistinguishability, branching-program packing and extraction, authentication-tree bounds, adaptive transcript involution, discrete Gaussian sampler bounds, and single-execution advantage coefficients $2045/511$ and $5111/511$ across every dimension $n \ge 2$ and both error laws. As documented in \texttt{SCOPE.md} inside the archive, the formalization models finite distributions on adaptive strategies and does not formalize asymptotic RAM or circuit clock semantics or assert LWE hardness.

\section*{Acknowledgements and disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}